\documentclass[12pt]{article}
\usepackage[letterpaper,textwidth=5.84in,textheight=8.12in,top=1.38in,headheight=16pt,headsep=22pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{18314B}
\definecolor{accent}{HTML}{784032}
\usepackage[linkcolor=accent,citecolor=accent,urlcolor=accent,colorlinks=true]{hyperref}
\hypersetup{pdftitle={A stable plurality lead},pdfauthor={Jaden Wong},pdfsubject={Exact margins under independent uniform votes}}
\newtheorem{thm}{Theorem}[section]

\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}

\newcommand{\lead}[1]{\par\medskip\noindent\textcolor{accent}{\textbf{#1}}\enspace}

\newcommand{\ceil}[1]{\left\lceil#1\right\rceil}

\newcommand{\E}{\mathbb E}

\renewcommand{\arraystretch}{1.1}
\selectfont
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\small\scshape Combinatorial probability}\par
\vspace{.8em}
\noindent{\color{ink}\huge\bfseries A stable plurality lead\par}
\vspace{.55em}
\noindent{\Large Exact margins under independent uniform votes\par}
\vspace{.9em}
\noindent Contributed by Jaden Wong \hfill {\small MSC 2020 \enspace 60C05}\par
\vspace{.6em}
{\color{accent}\hrule height 1pt}

\begin{abstract}
A unique plurality leader is called stable at budget $t$ if every reassignment of at most $t$ votes preserves its strict lead. We compute the full distribution of this budget under independent uniform votes by counting allocations with a cap. For a fixed number of votes and many choices we identify the dominant occupancy pattern and the first two terms of the stability probability. The tables also report mean distance to loss of a strict lead.
\end{abstract}
\section{A strict convention}
Consider $n$ distinct voters who independently choose one of $m\ge2$ options uniformly. Denote the two largest counts, including multiplicity, by $a,b$ and let $G=a-b$. A tie gives $G=0$. We ask how far the outcome lies from losing a unique leader. Margins of victory also arise in prediction from samples \cite{ref}. Here all counts are observed and a tie already ends the strict lead.

One edit reassigns one existing vote to a different option. An edit changes any pairwise margin by at most two. If $G>0$ we can move votes from the leader directly to a runner-up. After $\ceil{G/2}$ such moves the old leader no longer wins strictly. The required votes are available since $\ceil{G/2}\le a$. This proves that the distance $D$ to loss of the strict lead is $\ceil{G/2}$, including the initial tie convention. Consequently
\[
 R_t=\Pr(D>t)=\Pr(G\ge2t+1),\qquad
 \E D=\sum_{t\ge0}R_t .
\]
This test allows any pattern of coordinated edits. A random editing mechanism could produce a different probability.

\section{Counting the gap}
Let $U(m,n,h)$ count allocations of $n$ labelled votes to $m$ named choices with all counts at most $h$. For $h\ge0$ the empty allocation counts once and $n>mh$ gives zero. Otherwise for positive $m,n$,
\[
 U(m,n,h)=\sum_{j=0}^{\min(h,n)}
 \binom nj U(m-1,n-j,h).
\]
Choose exactly the voters of the first option and continue on the rest. The recursion disallows any count above $h$ and generates each legal assignment once.
\begin{thm}
For $1\le g\le n$, the number of ordered samples with $G\ge g$ is
\[
 T_g=m\sum_{a=g}^n\binom na U(m-1,n-a,a-g).
\]
\end{thm}
\begin{proof}
A positive gap identifies one unique leader. Choose its name and its $a$ votes. All other counts must be at most $a-g$. This condition is sufficient regardless of the number tied at the second highest count. Thus no extra multiplicity for runners-up enters.
\end{proof}
In particular the tie probability is $1-T_1/m^n$ and positive gaps have masses $(T_g-T_{g+1})/m^n$ with $T_{n+1}=0$. At two choices the counts sum to $n$ and $G$ has the parity of $n$. Specifically
\[
 T_g=2\sum_{a=\ceil{(n+g)/2}}^n\binom na .
\]
For $n=6$ a lead surviving one edit therefore needs at least five votes, and the probability is $14/64$. At three choices a four-vote leader can survive one edit if the other votes split.

\section{A sparse expansion}
Hold $n$ and $g$ fixed and let $m$ grow. If $n<g$ the event is impossible. At $n=g$ all votes must be unanimous, giving probability $m^{1-n}$. For $n\ge g+1$ put $r=n-g-1$.
\begin{prop}
For fixed positive $g$ and $n\ge g+1$,
\[
 \Pr(G\ge g)=
 \frac{\binom n{g+1}}{m^g}
 +\frac{\binom n{g+2}-\binom n{g+1}r(r+1)/2}{m^{g+1}}
 +O_n(m^{-g-2}).
\]
\end{prop}
\begin{proof}
A count of $g$ cannot lead by $g$ when votes remain. At count $g+1$ all other votes must occupy distinct choices, giving exactly
\[
 m\binom n{g+1}\prod_{i=1}^{r}(m-i).
\]
The product has leading power $m^r$ and relative correction $-r(r+1)/(2m)+O_n(m^{-2})$. At count $g+2$ the other $r-1$ votes, if present, may have occupancy at most two. Assigning them to distinct choices supplies the leading power. Any coincidence loses at least one free choice and hence one power of $m$. This contributes $\binom n{g+2}/m^{g+1}$ after normalization up to the stated error, and contributes zero if $r=0$. Every larger leader leaves at most $n-g-3$ votes and has at most $m$ possible names. Dividing by $m^n$ completes the estimate.
\end{proof}
For budget $t$ the leading exponent is $2t+1$ once $n\ge2t+2$. Conditional on surviving that budget, the leader then has exactly $2t+2$ votes and every occupied rival has one with probability tending to one. This describes the sparse regime only. The finite tables instead vary the sample size at nine fixed numbers of choices.

\lead{Verification.}
The attached \texttt{anc/check.py} regenerates the numerical tables using the Python standard library. All gap tails through seven votes and two through five choices were compared with a direct list of ordered samples. Lean 4.19.0 checked the strict threshold and rounding arithmetic twice. The main arguments and numerical tables are outside the formalization. OpenAI Codex generated the mathematics, manuscript and code under the direction of contributor Jaden Wong. No human review is claimed.

\clearpage\subsection*{2 choices}
Each row uses $n$ independent uniform votes. The middle probabilities require a strict lead after any one, two or three changes respectively. The final column is the mean distance to loss of a strict lead.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&tie&$R_1$&$R_2$&$R_3$&mean\\\midrule
3&0.00000&0.25000&0.00000&0.00000&1.25000\\
4&0.37500&0.12500&0.00000&0.00000&0.75000\\
5&0.00000&0.37500&0.06250&0.00000&1.43750\\
6&0.31250&0.21875&0.03125&0.00000&0.93750\\
7&0.00000&0.45312&0.12500&0.01562&1.59375\\
8&0.27344&0.28906&0.07031&0.00781&1.09375\\
9&0.00000&0.50781&0.17969&0.03906&1.73047\\
10&0.24609&0.34375&0.10938&0.02148&1.23047\\
11&0.00000&0.54883&0.22656&0.06543&1.85352\\
12&0.22559&0.38770&0.14600&0.03857&1.35352\\
13&0.00000&0.58105&0.26685&0.09229&1.96631\\
14&0.20947&0.42395&0.17957&0.05737&1.46631\\
15&0.00000&0.60724&0.30176&0.11847&2.07104\\
16&0.19638&0.45450&0.21011&0.07681&1.57104\\
17&0.00000&0.62906&0.33231&0.14346&2.16924\\
18&0.18547&0.48068&0.23788&0.09625&1.66924\\
19&0.00000&0.64761&0.35928&0.16707&2.26197\\
20&0.17620&0.50344&0.26318&0.11532&1.76197\\
21&0.00000&0.66362&0.38331&0.18925&2.35007\\
22&0.16819&0.52347&0.28628&0.13380&1.85007\\
23&0.00000&0.67764&0.40487&0.21004&2.43416\\
24&0.16118&0.54126&0.30746&0.15159&1.93416\\
25&0.00000&0.69004&0.42436&0.22952&2.51475\\
26&0.15498&0.55720&0.32694&0.16864&2.01475\\
27&0.00000&0.70111&0.44207&0.24779&2.59224\\
28&0.14945&0.57159&0.34493&0.18493&2.09224\\
29&0.00000&0.71107&0.45826&0.26493&2.66697\\
\bottomrule\end{tabular}\end{center}
\lead{Check at 29 votes.} Exactly 381753392 of the $2^{29}$ ordered samples survive every single change.
\clearpage\subsection*{3 choices}
Each row uses $n$ independent uniform votes. The middle probabilities require a strict lead after any one, two or three changes respectively. The final column is the mean distance to loss of a strict lead.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&tie&$R_1$&$R_2$&$R_3$&mean\\\midrule
3&0.22222&0.11111&0.00000&0.00000&0.88889\\
4&0.22222&0.03704&0.00000&0.00000&0.81481\\
5&0.37037&0.13580&0.01235&0.00000&0.77778\\
6&0.20576&0.17695&0.00412&0.00000&0.97531\\
7&0.19204&0.13580&0.02058&0.00137&0.96571\\
8&0.28807&0.21262&0.03338&0.00046&0.95839\\
9&0.18137&0.24249&0.02484&0.00290&1.08901\\
10&0.17284&0.20835&0.04679&0.00564&1.08799\\
11&0.24254&0.27237&0.06000&0.00412&1.09435\\
12&0.16430&0.29472&0.05069&0.00908&1.19108\\
13&0.15822&0.26541&0.07490&0.01302&1.19580\\
14&0.21311&0.31977&0.08746&0.01086&1.20673\\
15&0.15140&0.33735&0.07783&0.01798&1.28443\\
16&0.14680&0.31153&0.10253&0.02267&1.29235\\
17&0.19212&0.35857&0.11416&0.02000&1.30499\\
18&0.14122&0.37288&0.10448&0.02872&1.37059\\
19&0.13758&0.34976&0.12879&0.03385&1.38033\\
20&0.17621&0.39112&0.13946&0.03077&1.39359\\
21&0.13292&0.40307&0.12988&0.04062&1.45083\\
22&0.12995&0.38211&0.15341&0.04595&1.46160\\
23&0.16362&0.41895&0.16317&0.04256&1.47502\\
24&0.12598&0.42913&0.15377&0.05316&1.52613\\
25&0.12349&0.40993&0.17634&0.05856&1.53747\\
26&0.15335&0.44311&0.18529&0.05493&1.55085\\
27&0.12006&0.45192&0.17611&0.06601&1.59723\\
28&0.11794&0.43421&0.19768&0.07137&1.60888\\
29&0.14476&0.46436&0.20589&0.06757&1.62212\\
\bottomrule\end{tabular}\end{center}
\lead{Check at 29 votes.} Exactly 31869153858843 of the $3^{29}$ ordered samples survive every single change.
\clearpage\subsection*{4 choices}
Each row uses $n$ independent uniform votes. The middle probabilities require a strict lead after any one, two or three changes respectively. The final column is the mean distance to loss of a strict lead.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&tie&$R_1$&$R_2$&$R_3$&mean\\\midrule
3&0.37500&0.06250&0.00000&0.00000&0.68750\\
4&0.23438&0.01562&0.00000&0.00000&0.78125\\
5&0.35156&0.06250&0.00391&0.00000&0.71484\\
6&0.38086&0.10645&0.00098&0.00000&0.72656\\
7&0.25635&0.10278&0.00537&0.00024&0.85205\\
8&0.24994&0.09894&0.01178&0.00006&0.86084\\
9&0.28519&0.14380&0.01306&0.00043&0.87212\\
10&0.28182&0.16302&0.01265&0.00115&0.89500\\
11&0.22823&0.16242&0.02175&0.00145&0.95742\\
12&0.22790&0.16880&0.02777&0.00141&0.97018\\
13&0.24164&0.20057&0.02927&0.00281&0.99115\\
14&0.23876&0.21294&0.03135&0.00401&1.00968\\
15&0.20778&0.21523&0.04122&0.00449&1.05349\\
16&0.20682&0.22243&0.04683&0.00493&1.06790\\
17&0.21435&0.24632&0.04905&0.00714&1.08881\\
18&0.21256&0.25604&0.05219&0.00870&1.10513\\
19&0.19134&0.25912&0.06183&0.00948&1.14025\\
20&0.19023&0.26572&0.06721&0.01036&1.15457\\
21&0.19523&0.28478&0.06984&0.01314&1.17430\\
22&0.19392&0.29285&0.07340&0.01499&1.18935\\
23&0.17811&0.29598&0.08256&0.01603&1.21919\\
24&0.17710&0.30189&0.08770&0.01727&1.23301\\
25&0.18073&0.31766&0.09049&0.02044&1.25154\\
26&0.17967&0.32452&0.09420&0.02250&1.26567\\
27&0.16729&0.32751&0.10281&0.02376&1.29189\\
28&0.16640&0.33280&0.10768&0.02525&1.30516\\
29&0.16918&0.34615&0.11051&0.02867&1.32262\\
\bottomrule\end{tabular}\end{center}
\lead{Check at 29 votes.} Exactly 99772272769721104 of the $4^{29}$ ordered samples survive every single change.
\clearpage\subsection*{5 choices}
Each row uses $n$ independent uniform votes. The middle probabilities require a strict lead after any one, two or three changes respectively. The final column is the mean distance to loss of a strict lead.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&tie&$R_1$&$R_2$&$R_3$&mean\\\midrule
3&0.48000&0.04000&0.00000&0.00000&0.56000\\
4&0.28800&0.00800&0.00000&0.00000&0.72000\\
5&0.32640&0.03360&0.00160&0.00000&0.70880\\
6&0.41600&0.06560&0.00032&0.00000&0.64992\\
7&0.37632&0.07712&0.00186&0.00006&0.70272\\
8&0.29210&0.07067&0.00472&0.00001&0.78331\\
9&0.28278&0.08113&0.00673&0.00009&0.80518\\
10&0.30755&0.10883&0.00666&0.00030&0.80824\\
11&0.31158&0.12337&0.00807&0.00050&0.82037\\
12&0.28482&0.12618&0.01260&0.00054&0.85451\\
13&0.25732&0.13043&0.01601&0.00068&0.88983\\
14&0.25859&0.14452&0.01755&0.00121&0.90474\\
15&0.26536&0.16256&0.01892&0.00172&0.91789\\
16&0.26113&0.17090&0.02229&0.00202&0.93419\\
17&0.24655&0.17504&0.02728&0.00227&0.95820\\
18&0.23391&0.18191&0.03045&0.00283&0.98150\\
19&0.23436&0.19372&0.03246&0.00376&0.99583\\
20&0.23580&0.20629&0.03494&0.00447&1.01024\\
21&0.23156&0.21278&0.03897&0.00498&1.02564\\
22&0.22277&0.21759&0.04374&0.00555&1.04471\\
23&0.21528&0.22445&0.04687&0.00648&1.06322\\
24&0.21491&0.23398&0.04932&0.00768&1.07691\\
25&0.21472&0.24359&0.05235&0.00858&1.09081\\
26&0.21130&0.24921&0.05646&0.00932&1.10495\\
27&0.20539&0.25402&0.06095&0.01018&1.12124\\
28&0.20022&0.26024&0.06408&0.01138&1.13717\\
29&0.19948&0.26810&0.06681&0.01278&1.15011\\
\bottomrule\end{tabular}\end{center}
\lead{Check at 29 votes.} Exactly 49937533202421639725 of the $5^{29}$ ordered samples survive every single change.
\clearpage\subsection*{6 choices}
Each row uses $n$ independent uniform votes. The middle probabilities require a strict lead after any one, two or three changes respectively. The final column is the mean distance to loss of a strict lead.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&tie&$R_1$&$R_2$&$R_3$&mean\\\midrule
3&0.55556&0.02778&0.00000&0.00000&0.47222\\
4&0.34722&0.00463&0.00000&0.00000&0.65741\\
5&0.32407&0.02006&0.00077&0.00000&0.69676\\
6&0.40766&0.04257&0.00013&0.00000&0.63503\\
7&0.43510&0.05703&0.00077&0.00002&0.62273\\
8&0.37321&0.05666&0.00215&0.00000&0.68560\\
9&0.31466&0.05633&0.00356&0.00003&0.74526\\
10&0.30930&0.07004&0.00405&0.00009&0.76488\\
11&0.32671&0.08874&0.00423&0.00019&0.76644\\
12&0.33319&0.09918&0.00577&0.00024&0.77201\\
13&0.31644&0.10286&0.00839&0.00027&0.79508\\
14&0.29186&0.10626&0.01044&0.00039&0.82523\\
15&0.27915&0.11498&0.01164&0.00064&0.84813\\
16&0.28113&0.12773&0.01262&0.00089&0.86013\\
17&0.28406&0.13867&0.01439&0.00107&0.87012\\
18&0.27959&0.14464&0.01716&0.00122&0.88350\\
19&0.26869&0.14895&0.02000&0.00146&0.90180\\
20&0.25820&0.15494&0.02199&0.00186&0.92069\\
21&0.25342&0.16355&0.02356&0.00233&0.93614\\
22&0.25346&0.17288&0.02542&0.00271&0.94772\\
23&0.25237&0.18037&0.02798&0.00302&0.95924\\
24&0.24781&0.18541&0.03097&0.00338&0.97225\\
25&0.24119&0.19024&0.03371&0.00388&0.98700\\
26&0.23553&0.19631&0.03582&0.00451&1.00152\\
27&0.23264&0.20354&0.03781&0.00514&1.01434\\
28&0.23169&0.21070&0.04015&0.00566&1.02542\\
29&0.22980&0.21660&0.04295&0.00616&1.03663\\
\bottomrule\end{tabular}\end{center}
\lead{Check at 29 votes.} Exactly 7980890392020772559376 of the $6^{29}$ ordered samples survive every single change.
\clearpage\subsection*{8 choices}
Each row uses $n$ independent uniform votes. The middle probabilities require a strict lead after any one, two or three changes respectively. The final column is the mean distance to loss of a strict lead.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&tie&$R_1$&$R_2$&$R_3$&mean\\\midrule
3&0.65625&0.01562&0.00000&0.00000&0.35938\\
4&0.45117&0.00195&0.00000&0.00000&0.55078\\
5&0.35889&0.00879&0.00024&0.00000&0.65015\\
6&0.38666&0.02054&0.00003&0.00000&0.63391\\
7&0.45101&0.03215&0.00019&0.00000&0.58134\\
8&0.46725&0.03769&0.00059&0.00000&0.57103\\
9&0.42521&0.03747&0.00116&0.00000&0.61342\\
10&0.37206&0.03837&0.00163&0.00001&0.66796\\
11&0.34582&0.04553&0.00182&0.00003&0.70157\\
12&0.34742&0.05667&0.00199&0.00006&0.71129\\
13&0.35889&0.06632&0.00256&0.00007&0.71005\\
14&0.36373&0.07208&0.00358&0.00008&0.71201\\
15&0.35516&0.07512&0.00470&0.00011&0.72478\\
16&0.33771&0.07797&0.00560&0.00018&0.74605\\
17&0.32119&0.08283&0.00625&0.00026&0.76815\\
18&0.31245&0.09005&0.00683&0.00034&0.78477\\
19&0.31121&0.09809&0.00762&0.00041&0.79491\\
20&0.31243&0.10499&0.00877&0.00047&0.80182\\
21&0.31120&0.10996&0.01018&0.00055&0.80952\\
22&0.30584&0.11373&0.01158&0.00067&0.82016\\
23&0.29777&0.11758&0.01277&0.00083&0.83344\\
24&0.28988&0.12238&0.01377&0.00100&0.84733\\
25&0.28443&0.12818&0.01477&0.00116&0.85975\\
26&0.28176&0.13433&0.01593&0.00131&0.86988\\
27&0.28049&0.13997&0.01733&0.00146&0.87837\\
28&0.27875&0.14469&0.01890&0.00164&0.88659\\
29&0.27551&0.14869&0.02047&0.00185&0.89563\\
\bottomrule\end{tabular}\end{center}
\lead{Check at 29 votes.} Exactly 23008759260306737208327968 of the $8^{29}$ ordered samples survive every single change.
\clearpage\subsection*{10 choices}
Each row uses $n$ independent uniform votes. The middle probabilities require a strict lead after any one, two or three changes respectively. The final column is the mean distance to loss of a strict lead.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&tie&$R_1$&$R_2$&$R_3$&mean\\\midrule
3&0.72000&0.01000&0.00000&0.00000&0.29000\\
4&0.53100&0.00100&0.00000&0.00000&0.47000\\
5&0.41040&0.00460&0.00010&0.00000&0.59430\\
6&0.38970&0.01135&0.00001&0.00000&0.62166\\
7&0.43596&0.01940&0.00006&0.00000&0.58351\\
8&0.48412&0.02543&0.00021&0.00000&0.54152\\
9&0.48986&0.02759&0.00045&0.00000&0.53818\\
10&0.45483&0.02750&0.00073&0.00000&0.57340\\
11&0.40902&0.02884&0.00092&0.00001&0.62074\\
12&0.37834&0.03371&0.00101&0.00002&0.65640\\
13&0.36948&0.04109&0.00113&0.00002&0.67277\\
14&0.37501&0.04841&0.00143&0.00003&0.67486\\
15&0.38352&0.05390&0.00194&0.00004&0.67236\\
16&0.38612&0.05736&0.00255&0.00005&0.67384\\
17&0.37950&0.05966&0.00313&0.00007&0.68335\\
18&0.36605&0.06206&0.00360&0.00010&0.69970\\
19&0.35125&0.06557&0.00398&0.00014&0.71844\\
20&0.34007&0.07046&0.00435&0.00017&0.73491\\
21&0.33450&0.07615&0.00482&0.00020&0.74668\\
22&0.33333&0.08173&0.00545&0.00023&0.75410\\
23&0.33364&0.08645&0.00624&0.00027&0.75933\\
24&0.33272&0.09017&0.00709&0.00032&0.76487\\
25&0.32925&0.09323&0.00791&0.00039&0.77230\\
26&0.32346&0.09624&0.00865&0.00047&0.78191\\
27&0.31666&0.09965&0.00931&0.00056&0.79289\\
28&0.31038&0.10365&0.00996&0.00064&0.80389\\
29&0.30570&0.10809&0.01066&0.00072&0.81380\\
\bottomrule\end{tabular}\end{center}
\lead{Check at 29 votes.} Exactly 10808736333486253959137345200 of the $10^{29}$ ordered samples survive every single change.
\clearpage\subsection*{15 choices}
Each row uses $n$ independent uniform votes. The middle probabilities require a strict lead after any one, two or three changes respectively. The final column is the mean distance to loss of a strict lead.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&tie&$R_1$&$R_2$&$R_3$&mean\\\midrule
3&0.80889&0.00444&0.00000&0.00000&0.19556\\
4&0.65956&0.00030&0.00000&0.00000&0.34074\\
5&0.52847&0.00140&0.00002&0.00000&0.47295\\
6&0.44957&0.00371&0.00000&0.00000&0.55414\\
7&0.43253&0.00708&0.00001&0.00000&0.57456\\
8&0.46079&0.01077&0.00003&0.00000&0.55001\\
9&0.50317&0.01376&0.00007&0.00000&0.51066\\
10&0.53125&0.01539&0.00014&0.00000&0.48428\\
11&0.53180&0.01586&0.00021&0.00000&0.48428\\
12&0.50832&0.01606&0.00028&0.00000&0.50802\\
13&0.47384&0.01702&0.00033&0.00000&0.54351\\
14&0.44172&0.01929&0.00036&0.00000&0.57793\\
15&0.41999&0.02271&0.00041&0.00001&0.60313\\
16&0.41049&0.02667&0.00049&0.00001&0.61668\\
17&0.41070&0.03047&0.00063&0.00001&0.62041\\
18&0.41609&0.03366&0.00082&0.00001&0.61839\\
19&0.42198&0.03608&0.00103&0.00001&0.61514\\
20&0.42479&0.03786&0.00123&0.00002&0.61432\\
21&0.42269&0.03927&0.00143&0.00003&0.61803\\
22&0.41579&0.04070&0.00160&0.00003&0.62653\\
23&0.40562&0.04245&0.00175&0.00004&0.63861\\
24&0.39443&0.04471&0.00190&0.00005&0.65222\\
25&0.38436&0.04748&0.00207&0.00006&0.66525\\
26&0.37680&0.05062&0.00227&0.00007&0.67615\\
27&0.37221&0.05386&0.00252&0.00007&0.68425\\
28&0.37014&0.05696&0.00282&0.00009&0.68973\\
29&0.36960&0.05975&0.00315&0.00010&0.69340\\
\bottomrule\end{tabular}\end{center}
\lead{Check at 29 votes.} Exactly 763797920493198532828289585090175 of the $15^{29}$ ordered samples survive every single change.
\clearpage\subsection*{20 choices}
Each row uses $n$ independent uniform votes. The middle probabilities require a strict lead after any one, two or three changes respectively. The final column is the mean distance to loss of a strict lead.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&tie&$R_1$&$R_2$&$R_3$&mean\\\midrule
3&0.85500&0.00250&0.00000&0.00000&0.14750\\
4&0.73388&0.00013&0.00000&0.00000&0.26625\\
5&0.61346&0.00060&0.00001&0.00000&0.38714\\
6&0.51947&0.00164&0.00000&0.00000&0.48217\\
7&0.46777&0.00330&0.00000&0.00000&0.53554\\
8&0.45968&0.00539&0.00001&0.00000&0.54573\\
9&0.48323&0.00753&0.00002&0.00000&0.52431\\
10&0.51933&0.00926&0.00004&0.00000&0.48997\\
11&0.54965&0.01032&0.00007&0.00000&0.46074\\
12&0.56276&0.01076&0.00010&0.00000&0.44810\\
13&0.55614&0.01091&0.00013&0.00000&0.45490\\
14&0.53442&0.01123&0.00015&0.00000&0.47696\\
15&0.50558&0.01209&0.00016&0.00000&0.50668\\
16&0.47733&0.01364&0.00018&0.00000&0.53649\\
17&0.45496&0.01577&0.00021&0.00000&0.56102\\
18&0.44082&0.01825&0.00025&0.00000&0.57768\\
19&0.43478&0.02078&0.00031&0.00000&0.58631\\
20&0.43511&0.02311&0.00040&0.00000&0.58840\\
21&0.43926&0.02510&0.00049&0.00000&0.58633\\
22&0.44458&0.02670&0.00059&0.00001&0.58271\\
23&0.44878&0.02796&0.00069&0.00001&0.57988\\
24&0.45026&0.02898&0.00079&0.00001&0.57952\\
25&0.44829&0.02991&0.00087&0.00001&0.58251\\
26&0.44301&0.03092&0.00096&0.00002&0.58888\\
27&0.43520&0.03212&0.00103&0.00002&0.59797\\
28&0.42603&0.03359&0.00111&0.00002&0.60870\\
29&0.41676&0.03535&0.00120&0.00003&0.61982\\
\bottomrule\end{tabular}\end{center}
\lead{Check at 29 votes.} Exactly 1897650563368726769710039654021048400 of the $20^{29}$ ordered samples survive every single change.


\begin{thebibliography}{9}
\bibitem{ref} A. Bhattacharyya and P. Dey. \href{https://arxiv.org/abs/1502.04354}{Sample Complexity for Winner Prediction in Elections}.
\end{thebibliography}
\end{document}